\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage{microtype,booktabs}
\usepackage[a4paper,textwidth=155mm,textheight=234mm,headsep=7mm,
            headheight=14pt,footskip=12mm,centering]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{19,76,99}
\usepackage[unicode,bookmarksnumbered=true,colorlinks=true,
 linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={Kimura finiteness and smash-nilpotence on fourth powers over finite fields},
 pdfauthor={}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Ql}{\mathbf Q_\ell}
\newcommand{\Qlb}{\overline{\mathbf Q}_\ell}
\newcommand{\one}{\mathbf 1}
\newcommand{\LL}{\mathbf L}
\newcommand{\id}{\mathrm{id}}
\newcommand{\num}{\mathrm{num}}

\newcommand{\nc}{\mathrm{nc}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Chow}{\mathrm{Chow}}
\newcommand{\NChow}{\mathrm{NChow}}
\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\Knc}{K_{\nc}}
\newcommand{\Vnc}{V_{\nc}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cD}{\mathcal D}

\newcommand{\cT}{\mathcal T}

\newcommand{\pts}{\operatorname{ptr}_{2}}
\newcommand{\bP}{\mathbf P}
\newcommand{\tens}{\otimes}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Perf}{Perf}
\DeclareMathOperator{\NS}{NS}

\DeclareMathOperator{\Pic}{Pic}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title[Kimura finiteness and fourth powers]{Kimura finiteness and smash-nilpotence\\
 on fourth powers over finite fields}
\date{}
\begin{document}
\begin{abstract}
Let $X$ be a neat K3 surface over a finite field, for example an ordinary
K3 surface. We show that Kimura finiteness of the noncommutative Chow
motive of $\Perf(X)$ is equivalent to Voevodsky's noncommutative
nilpotence conjecture for $\Perf(X^4)$. In fact it suffices to test a
single numerically trivial class in $K_0(X^4)_{\Q}$. The main ingredient
is a divided difference attached to an endomorphism with simple spectrum.
Its composition-nilpotence detects Kimura finiteness in a rigid symmetric
tensor category with a super realization. We apply this criterion to
varieties satisfying Tate hypotheses. For a double plane
over $\F_3$ we give a correspondence whose commutators detect two Chow
dimension equalities and whose vanishing detects Kimura finiteness.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
One way to test finite-dimensionality of a motive is to study nilpotence
of correspondences on its tensor powers. We ask how few powers suffice.
For a K3 surface over a finite field we can use endomorphisms of the
\emph{tensor square}. Viewed as cycles, they live on the fourth power
of the surface.

Throughout, Chow groups, motives and Grothendieck groups have rational
coefficients unless indicated otherwise. Products are over the stated
ground field. Write $h(Y)$ for the Chow motive of a smooth projective
variety $Y$ and $\Perf(Y)$ for the dg category of perfect complexes.
For a smooth proper dg category $\cA$ put
\[
\begin{aligned}
 \Knc(\cA)&\colon\quad U(\cA)_{\Q}\ \text{is Kimura-finite in }\NChow(k)_{\Q},\\
 \Vnc(\cA)&\colon\quad
  \text{every numerically trivial }\xi\in K_0(\cA)_{\Q}
  \text{ satisfies }\xi^{\boxtimes m}=0
  \text{ for some }m\ge 1 .
\end{aligned}
\]
Here $U$ is the noncommutative Chow motive. Numerical triviality in the
second line means membership in the radical of the Euler pairing, and
the exterior product takes values in $K_0(\cA^{\tens m})_{\Q}$. An object
$L$ is \emph{Kimura-finite} if it has a decomposition $L_+\oplus L_-$
with $\bigwedge^r L_+=0$ and $\Sym^s L_-=0$ for some $r,s\ge 1$.
For $\Knc$ see also \cite[Section 2.10]{Survey}.

\begin{theorem}\label{thm:main}
Let $X$ be a neat K3 surface over a finite field. The following assertions
are equivalent.
\begin{enumerate}
\item[\rm (i)] $\Knc(\Perf(X))$ holds.
\item[\rm (ii)] $h(X)$ is Kimura-finite.
\item[\rm (iii)] Every numerically trivial element of
 $\End_{\Chow}(h(X^2))=\CH^4(X^4)_{\Q}$ is nilpotent under composition.
\item[\rm (iv)] $\Vnc(\Perf(X^4))$ holds.
\item[\rm (v)] Rational and numerical equivalence agree on $X^n$ in every
 codimension for every $n\ge 1$.
\end{enumerate}
In \textup{(iv)} one can replace $4$ by any fixed $n\ge 4$. For every K3
surface over a finite field, without neatness, \textup{(i)--(iii)}
remain equivalent and follow from \textup{(iv)}.
\end{theorem}

Neatness concerns multiplicative relations between Frobenius eigenvalues
(Definition~\ref{def:neat}). It holds for all ordinary K3 surfaces.
For these surfaces the theorem identifies two conjectures.
Their common truth value remains open in general.

\newpage
\subsection*{The individual cycle}
Choose a rational correspondence $a\in\CH^2(X^2)_{\Q}$ with distinct
eigenvalues on total geometric
cohomology, let $P$ be its monic characteristic polynomial, and put
$x=a\tens 1$, $y=1\tens a$. If $s$ exchanges the two factors, set
\begin{equation}\label{eq:introZ}
 Z_a=(1-s)\,D_P(x,y),\qquad
 D_P(T,U)=\frac{P(T)-P(U)}{T-U}\in\Q[T,U].
\end{equation}
The quotient is taken in a polynomial ring before evaluation.
Since K3 cohomology is even, the divided difference kills pairs of
distinct eigenlines, and $1-s$ kills the square of each eigenline.
Thus $Z_a$ is homologically trivial. With
$\kappa_a=\ch^{-1}(Z_a)\in K_0(X^4)_{\Q}$ we prove, for every K3 surface
over a finite field,
\begin{equation}\label{eq:witness}
 \Knc(\Perf(X))\quad\Longleftrightarrow\quad
 \kappa_a^{\boxtimes m}=0\ \text{for some }m\ge1
 \quad\Longleftrightarrow\quad \kappa_a=0 .
\end{equation}
A central point is to deduce a polynomial identity for $a$ in the Chow
category itself. Assuming $P(a)=0$ from the outset would skip this step.

\subsection*{Relation to earlier criteria}
Kimura's nilpotence theorem and its tensor-categorical form are due to
Kimura and Andr\'e--Kahn \cite{Kim,AK}. Jannsen
\cite[Corollaries 3.9 and 3.10]{Jan} and Del Padrone--Mazza
\cite[Theorem 2.2]{DPM} relate finite-dimensionality to nilpotence on
powers under a sign hypothesis. For K3 surfaces, Yin \cite{Yin} gives
a criterion in terms of the cycle class map on tautological rings of
powers. Our argument uses extra correspondences supplied by the Tate
conjecture for the square. The simple spectrum makes it possible to use
just one endomorphism of the tensor square. For the reverse implication
to rational equivalence we use Jannsen's finite-field argument
\cite[Theorem 4.8 and Corollary 4.10]{Jan}. The passage between the two
nilpotence conjectures uses Bernardara--Marcolli--Tabuada \cite{BMT}.

For the double plane of Section~\ref{sec:example},
Proposition~\ref{prop:commute} compares the two dimension equalities
on the square with a single vanishing on the fourth power.

\section{A divided difference on the tensor square}\label{sec:criterion}

Let $\cT$ be a rigid, idempotent-complete, $\Q$-linear additive symmetric
monoidal category with $\End(\one)=\Q$. Let
\[
 H\colon\cT\longrightarrow \mathrm{sVect}_{\Omega}
\]
be a $\Q$-linear symmetric monoidal functor to finite-dimensional super
vector spaces over an algebraically closed field of characteristic zero.
We do not require $H$ to be faithful. The trace in $\cT$ is carried to
supertrace. An endomorphism $v$ of $L$ is \emph{numerically trivial} if
$\tr(wv)=0$ for every $w\in\End(L)$. In particular $H(v)=0$ suffices.
We use two standard facts. Kimura-finite objects are closed under direct
summands, finite sums and tensor products, and their numerically trivial
endomorphisms are nilpotent under composition
\cite{Kim,AK}.

Suppose that $H(L)$ has total dimension $b>0$ and $a\in\End(L)$ has $b$
distinct eigenvalues on $H(L)$. Each eigenline has a parity
$\epsilon_\alpha\in\{+1,-1\}$, with $+1$ denoting even. Put
\[
 P_\epsilon(T)=\prod_{\epsilon_\alpha=\epsilon}(T-\alpha),\qquad
 b_\epsilon=\deg P_\epsilon,\qquad P=P_+P_- .
\]

\begin{lemma}\label{lem:rational}
The two polynomials $P_+$ and $P_-$ belong to $\Q[T]$.
\end{lemma}
\begin{proof}
Put $t_i=\tr(a^i)=\sum_\alpha\epsilon_\alpha\alpha^i$ for $i\ge0$.
The matrix $(t_{i+j})_{0\le i,j<b}$ is a Vandermonde matrix times
$\operatorname{diag}(\epsilon_\alpha)$ times the transposed Vandermonde
matrix. It is invertible over $\Q$. Writing $P(T)=\sum_{j=0}^b c_jT^j$
with $c_b=1$, the equations $\sum_{j=0}^b t_{i+j}c_j=0$ for $0\le i<b$
therefore give $c_j\in\Q$. Over a splitting field of $P$, the first $b$
power sums $t_0,\ldots,t_{b-1}$ determine the signs uniquely by the
same Vandermonde argument. Each Galois automorphism thus preserves the
sign attached to a root. This proves the claim.
\end{proof}

Choose $e_+,e_-\in\Q[T]$ with $e_++e_-=1$ and
$e_\epsilon(\alpha)=1$ if $\epsilon_\alpha=\epsilon$, zero otherwise.
If one parity is absent, use the constant polynomials $1$ and $0$.
These polynomials need not give idempotents on $L$.
In $\End(L^{\tens 2})$ write $x=a\tens 1$, $y=1\tens a$, and let $s$
be the symmetry. Define
\begin{equation}\label{eq:Z}
 Z_a=\sum_{\epsilon=\pm1}(1-\epsilon s)
             D_P(x,y)e_\epsilon(x)e_\epsilon(y).
\end{equation}
Every polynomial multiplying $1-\epsilon s$ is symmetric in $x,y$,
so it commutes with $s$. On a pair of distinct eigenlines $D_P$ vanishes.
On the square of an eigenline $H(s)$ is multiplication by
$\epsilon_\alpha$. In particular $H(Z_a)=0$.

\begin{theorem}\label{thm:tensor}
Under these assumptions the following are equivalent.
\begin{enumerate}
\item[\rm (a)] $L$ is Kimura-finite.
\item[\rm (b)] $Z_a^m=0$ for some $m\ge1$, where multiplication is composition.
\item[\rm (c)] $Z_a=0$.
\end{enumerate}
If they hold, $P(a)=0$. Over a splitting field, $L$ decomposes into
summands $L_\alpha$ on which $a=\alpha\,\id$ and the symmetry on
$L_\alpha^{\tens 2}$ is $\epsilon_\alpha\,\id$.
\end{theorem}

\begin{proof}
If $L$ is Kimura-finite, so is $L^{\tens 2}$. Nilpotence applied to $Z_a$
gives (b). The rest of the proof starts from (b).

\smallskip\noindent
\emph{Step 1. A polynomial identity before splitting.}
Write $\pts$ for the categorical trace over the second factor. For any
polynomial $f(T,U)=\sum f_{ij}T^i U^j$ the identities
\begin{equation}\label{eq:partial}
 \pts f(x,y)=\sum f_{ij}a^i\tr(a^j),\qquad
 \pts\big(s f(x,y)\big)=f(a,a)
\end{equation}
hold in $\cT$. Indeed, closing the second factor of $s(v\tens w)$
gives $wv$ by the duality triangle identities. The sign in a super
realization is already part of its symmetry.

The two summands in \eqref{eq:Z} have product zero. Since
$(1-\epsilon s)^m=2^{m-1}(1-\epsilon s)$, multiplication of $Z_a^m=0$
on the right by $(x-y)^m e_\delta(y)$ gives, after division by $2^{m-1}$,
\begin{equation}\label{eq:mult}
 \sum_{\epsilon=\pm1}
 (1-\epsilon s)\big(P(x)-P(y)\big)^m
 e_\epsilon(x)^m e_\epsilon(y)^m e_\delta(y)=0 .
\end{equation}
Take $\pts$. Every term containing $s$ disappears by substitution
$x=y$. In the other terms, positive powers of $P(y)$ give trace zero
because $P(H(a))=0$. The remaining scalar traces are
\[
 \tr\!\left(e_\epsilon(a)^m e_\delta(a)\right)
   =\begin{cases}
      \delta b_\delta & \text{if }\epsilon=\delta,\\
      0               & \text{if }\epsilon\ne\delta .
     \end{cases}
\]
For every parity present we obtain
$P(a)^m e_\delta(a)^m=0$. If both are present,
$e_+^m$ and $e_-^m$ are coprime. In either case this proves
\begin{equation}\label{eq:Pm}
                         P(a)^m=0 .
\end{equation}

\smallskip\noindent
\emph{Step 2. Splitting and the symmetry.}
Extend coefficients to a splitting field $E\subset\Omega$ of $P$,
taking the idempotent completion after scalar extension.
By \eqref{eq:Pm}, the Chinese remainder idempotents for
$\prod_\alpha (T-\alpha)^m$ split the \emph{whole} object into
$L=\bigoplus_\alpha L_\alpha$. Each $H(L_\alpha)$ is the corresponding
eigenline, and $(a-\alpha)^m=0$ on $L_\alpha$.

On $L_\alpha^{\tens 2}$ both $x-\alpha$ and $y-\alpha$ are commuting
nilpotents. Thus
\[
 D_P(x,y)e_{\epsilon_\alpha}(x)e_{\epsilon_\alpha}(y)
\]
is a unit there, with constant term $P'(\alpha)\ne 0$ in those
nilpotents. It commutes with $s$. Restrict $Z_a^m$ to the image of
$(1-\epsilon_\alpha s)/2$ in this square. The term for the other sign
is zero, and the displayed unit times $2$ acts invertibly. The image
must therefore be zero. This gives $s=\epsilon_\alpha\,\id$ on that
square, or equivalently
\[
 \bigwedge\nolimits^2 L_\alpha=0\quad(\epsilon_\alpha=1),
 \qquad
 \Sym^2 L_\alpha=0\quad(\epsilon_\alpha=-1).
\]
The two sums by parity descend to $\Q$ by the Chinese remainder
idempotents for $P_+^m$ and $P_-^m$. The direct sum formulas for exterior
and symmetric powers kill the respective powers $b_++1$ and $b_-+1$
over $E$. The same vanishings hold over $\Q$, since scalar extension is
injective on morphisms. This proves (a).

\smallskip\noindent
\emph{Step 3. Removing the exponent.}
For $v\in\End(L_\alpha)$ naturality of the scalar symmetry implies
$v\tens 1=1\tens v$. Taking the partial trace gives
\begin{equation}\label{eq:line}
              \epsilon_\alpha v=\tr(v)\id_{L_\alpha}.
\end{equation}
In particular $a$ acts on $L_\alpha$ by the scalar $\alpha$. Thus
$P(a)=0$. Now $D_P$ vanishes on every distinct pair of summands, and
on each equal pair the appropriate factor $1-\epsilon_\alpha s$ is zero.
Hence $Z_a=0$ over $E$ and over $\Q$, proving (c). The implication
\textup{(c)} $\Rightarrow$ \textup{(b)} is immediate.
\end{proof}

\begin{remark}\label{rem:simple}
The hypothesis concerns the spectrum on the realization. In
particular, no algebraicity of $a$ in $\End(L)$ or finiteness of
$\dim_{\Q}\End(L)$ is assumed. If $H(L)$ is purely even,
\eqref{eq:mult} reduces to $(1-s)(P(x)-P(y))^m=0$ and its partial
trace is $bP(a)^m=0$.
\end{remark}

\section{From tensor powers to noncommutative motives}\label{sec:nc}

\subsection{A test for a smooth proper category}
For smooth proper $k$-linear dg categories one has
\[
 U(\cA)_{\Q}^{\vee}=U(\cA^{\op})_{\Q},\qquad
 \Hom\big(U(\cA)_{\Q},U(\cD)_{\Q}\big)
       =K_0(\cA^{\op}\tens\cD)_{\Q}.
\]
The Euler radical in $K_0(\cD)_{\Q}$ corresponds to numerical triviality
of maps $\one\to U(\cD)_{\Q}$. Indeed, maps in the other direction
come from perfect modules over $\cD^{\op}$. Dualizing a perfect
$\cD$-module identifies their pairing by composition with the Euler
pairing. The two radicals agree by Serre duality.
Over a finite field of characteristic $p$, the functor
$TP_{\pm}(-)[1/p]$, with coefficients extended from
$W(k)[1/p]$ to an algebraic closure, supplies a super realization
\cite[Sections 6 and 7]{TabTP}.

\begin{proposition}\label{prop:nc}
Let $L=U(\cA)_{\Q}$, and assume $L$ admits an endomorphism $a$ with
simple spectrum on a nonzero super realization as in
Section~\ref{sec:criterion}. Put
$\cD=(\cA^{\op}\tens\cA)^{\tens 2}$.
There is a numerically trivial $\zeta_a\in K_0(\cD)_{\Q}$ such that
\[
 \Knc(\cA)\quad\Longleftrightarrow\quad
 \zeta_a^{\boxtimes m}=0\ \text{for some }m\ge1
 \quad\Longleftrightarrow\quad \zeta_a=0.
\]
In particular $\Vnc(\cD)$ implies $\Knc(\cA)$.
\end{proposition}
\begin{proof}
For $B=L^{\tens 2}$ use rigidity and a permutation of factors to obtain
\[
 \End(B)\simeq\Hom(\one,B^\vee\tens B)
          \simeq K_0(\cD)_{\Q}.
\]
Take the class of $Z_a$ under this identification. Pairing with a map
$B^\vee\tens B\to\one$ is the trace pairing with an endomorphism of $B$,
so $\zeta_a$ is numerically trivial. An exterior power corresponds,
after reordering, to $Z_a^{\tens m}$. Contracting successive outputs
with inputs takes $Z_a^{\tens m}$ to $Z_a^m$ under composition.
Consequently exterior nilpotence implies composition-nilpotence.
Theorem~\ref{thm:tensor} gives all the implications.
\end{proof}

\subsection{Recovering the Chow grading}
We give the comparison of Kimura finiteness explicitly because a
projector defining a splitting in noncommutative motives can have
components of several codimensions. The forward direction below is the
comparison of Tabuada \cite[Theorem 2.1]{Tab}.

\begin{proposition}\label{prop:reflection}
Let $Y$ be a smooth projective variety over a field $k$. Then
\[
      h(Y)\ \text{is Kimura-finite}
        \quad\Longleftrightarrow\quad \Knc(\Perf(Y)).
\]
\end{proposition}
\begin{proof}
Use the fully faithful symmetric monoidal embedding of the Chow orbit
category modulo Tate twist in $\NChow(k)_{\Q}$
\cite[Proposition 4.1]{BMT}. The image of $h(Y)$ is $U(\Perf(Y))_{\Q}$.
The forward implication follows by applying the tensor functor.
For the reverse implication work in the idempotent completion of the
orbit category. Full faithfulness lifts both the splitting idempotent and
the vanishings of its exterior and symmetric powers to this category.
Denote by $B$ the image of $h(Y)$ there, and let
\[
 e=\sum_j e_j\ \in\End(B)
    =\bigoplus_{j\in\Z}\Hom_{\Chow}\big(h(Y),h(Y)(j)\big)
\]
be the idempotent for the even summand of a Kimura decomposition.

Choose a basis of the geometric $\ell$-adic Tate line for
$\ell\ne\operatorname{char}k$. After forgetting Galois action and
retaining parity, the graded realization factors through the orbit
category, using that basis for every twist. It extends to the
idempotent completion. An even Kimura object realizes in even parity
only, since an odd line has nonzero exterior powers of all orders.
The analogous fact for symmetric powers applies to the odd summand.
Thus $H(e)$ is the projector onto even cohomology. In particular it
preserves the original cohomological degree. Since $e_j$ shifts this
degree by $2j$, it follows that $H(e_0)=H(e)$.

Now $e_0^2-e_0$ realizes as zero. Kimura nilpotence for $B$ shows that
$(e_0^2-e_0)^N=0$ for some $N\ge1$, already in $\End_{\Chow}(h(Y))$
by injectivity in degree zero. Choose $f\in\Q[T]$ congruent to $0$
modulo $T^N$ and to $1$ modulo $(T-1)^N$. Then $p=f(e_0)$ is a Chow
idempotent with $H(p)=H(e)$. In the orbit category the element
\[
                     u=pe+(1-p)(1-e)
\]
satisfies $ue=pu$. Since $H(u)=1$, another application of Kimura
nilpotence makes $u-1$ nilpotent. Thus $u$ is invertible. The splitting
given by $p$ has the same exterior and symmetric power vanishings as
the one given by $e$. The former vanishings are degree-zero identities
of Chow projectors, hence hold in Chow motives themselves.
\end{proof}

\subsection{From a cycle to a class in \texorpdfstring{$K_0$}{K0}}
For a smooth projective $W$ write $V(W)$ for the assertion \cite{Voe} that
every numerically trivial rational cycle $z$ is smash-nilpotent, that
is, $z^{\boxtimes m}=0$ in $\CH^*(W^m)_{\Q}$ for some $m\ge1$.
Bernardara--Marcolli--Tabuada \cite[Theorem 1.1]{BMT} prove that
\begin{equation}\label{eq:BMT}
                 V(W)\quad\Longleftrightarrow\quad\Vnc(\Perf(W)).
\end{equation}
For individual classes we will use
$\ch\colon K_0(W)_{\Q}\xrightarrow{\sim}\CH^*(W)_{\Q}$.
It respects exterior products. Numerical triviality corresponds under
this map by Riemann--Roch, since
\[
     \chi(\xi,\eta)=\deg\big(\ch(\xi^\vee)\ch(\eta)
                                  \operatorname{td}(T_W)\big)_{\dim W}.
\]
Duality changes signs by codimension and multiplication by the Todd
class is invertible. The numerical radical on cycles is taken against
all complementary classes. In particular $\ch^{-1}(Z_a)$ tests exactly
the exterior powers of $Z_a$. We only use the Chern character for this
purpose. All compositions of correspondences are taken in Chow motives.

\section{The finite-field criterion}\label{sec:finite}

Let $k=\F_q$, let $\ell\nmid q$, and write $H^i(Y)$ for
$H^i_{\et}(Y_{\bar k},\Ql)$, with geometric Frobenius $F$. We use
contravariant Chow motives, with Lefschetz motive $\LL$ and
$\CH^r(W)_{\Q}=\Hom(\LL^r,h(W))$. A cycle $C$ on $Y\times Y$ acts by
pullback to the first factor, intersection with $C$ and pushforward to
the second. Thus the transpose of the graph of the $q$-power Frobenius
morphism acts as $F$ in cohomology. Write $T^r(W)$ for surjectivity of
\[
 \CH^r(W)_{\Q}\tens_{\Q}\Ql \longrightarrow
                  H^{2r}(W)(r)^{F=1},
\]
and $T(W)$ for the conjunction over $r$.

\begin{lemma}\label{lem:separate}
Suppose $Y$ is nonempty, smooth projective of pure dimension $d$,
$F$ acts semisimply on $H^*(Y)$, and $T^d(Y^2)$ holds. There exists an
$a\in\CH^d(Y^2)_{\Q}$ whose action on total cohomology has simple
spectrum over $\Qlb$.
\end{lemma}
\begin{proof}
By K\"unneth and Poincar\'e duality the span of the actions of rational
correspondences over $\Ql$ is
\[
               \prod_i\End_{\Ql[F]}\!\big(H^i(Y)\big).
\]
Take finitely many rational correspondences spanning this algebra after
realization. Over $\Qlb$ choose a homogeneous Frobenius eigenbasis.
The algebra contains all diagonal matrices in this basis, including a
matrix with pairwise distinct entries. The discriminant of the
characteristic polynomial of a linear combination of the chosen
correspondences is thus a nonzero polynomial in the coefficients.
Since $\Q$ is infinite, a rational tuple avoids its zero set.
\end{proof}

\begin{lemma}[Finite-field argument of Jannsen]\label{lem:jannsen}
Let $W$ be smooth projective of pure dimension $D$ over $k$. Suppose
$h(W)$ is Kimura-finite, $F$ is semisimple on its cohomology, and both
$T^r(W)$ and $T^{D-r}(W)$ hold. Then every numerically trivial element of
$\CH^r(W)_{\Q}$ is zero.
\end{lemma}
\begin{proof}
This is a case of \cite[Theorem 4.8]{Jan}. We recall the argument.
Semisimplicity and duality give a perfect pairing between the
$q^r$-eigenspace in $H^{2r}(W)$ and the $q^{D-r}$-eigenspace in
$H^{2D-2r}(W)$. The two Tate hypotheses supply rational cycles
$c_i,d_j$ whose classes are bases over $\Ql$ of these spaces. The matrix
of degrees $\deg(c_i d_j)$ is rational and invertible. Changing the
$d_j$ by rational linear combinations makes the two bases dual.

Write $\Phi$ for Frobenius pullback as a correspondence. Then
$e=\sum_i d_i\times c_i$ is a Chow projector. Its realization projects
onto the full $q^r$-eigenspace on total cohomology, by the Weil weights
\cite{Del} and the compatibility of the pairing with Frobenius. On
$B=(W,1-e)$ the endomorphism
\[
                  b=(1-e)(\Phi-q^r)(1-e)
\]
is invertible after realization. It has a polynomial inverse there
with rational coefficients. Indeed, the characteristic polynomial of
$F$ on total cohomology is rational, and one can remove the entire
$q^r$-factor before applying B\'ezout to $T-q^r$. For the resulting
polynomial $v$, the error $1-v(b)b$ on $B$ is homologically trivial,
hence nilpotent by Kimura finiteness. A finite geometric series gives
an inverse to $b$ on $B$.

A numerically trivial $z\in\CH^r(W)_{\Q}$ satisfies $ez=0$.
Moreover $\Phi z=q^r z$ in Chow groups, since the $q$-power Frobenius
pullback multiplies a codimension-$r$ cycle on a smooth variety by $q^r$.
Thus $z$ factors through $B$ and $bz=0$. Invertibility gives $z=0$.
\end{proof}

\begin{theorem}\label{thm:finite}
Suppose $Y$ satisfies the assumptions of Lemma~\ref{lem:separate}.
Take any $a$ as there, form \eqref{eq:Z} on $h(Y)$, and let
$\kappa_a=\ch^{-1}(Z_a)\in K_0(Y^4)_{\Q}$.
The following conditions are equivalent.
\begin{enumerate}
\item[\rm (a)] $\Knc(\Perf(Y))$ holds.
\item[\rm (b)] $h(Y)$ is Kimura-finite.
\item[\rm (c)] Every numerically trivial endomorphism of $h(Y^2)$ is
 nilpotent for composition.
\item[\rm (d)] $\kappa_a^{\boxtimes m}=0$ for some $m\ge1$.
\item[\rm (e)] $\kappa_a=0$.
\end{enumerate}
They follow from $\Vnc(\Perf(Y^4))$. If $T(Y^4)$ holds, they are
equivalent to $\Vnc(\Perf(Y^4))$ and to equality of rational and
numerical equivalence on $Y^4$. If $T(Y^n)$ holds for every $n\ge1$,
they are also equivalent to the assertions in
Theorem~\ref{thm:main} with $X$ replaced by $Y$.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:reflection} gives (a) $\Leftrightarrow$ (b), and
Kimura nilpotence gives (b) $\Rightarrow$ (c). The class
$Z_a\in\CH^{2d}(Y^4)_{\Q}$ realizes as zero in $\End(H^*(Y^2))$,
hence is homologically trivial by K\"unneth and duality. Its
composition-nilpotence implies (b) and (e) by Theorem~\ref{thm:tensor}.
Thus (c) suffices. Also (e) implies (d), which gives
$Z_a^{\boxtimes m}=0$ by the Chern character. Composing $m$ copies
amounts to pulling the exterior product back along the diagonals
identifying each output with the next input, then pushing forward to
the two end factors. Hence $Z_a^m=0$, proving (b).
Numerical triviality of $\kappa_a$ gives (d) under $\Vnc(\Perf(Y^4))$.

For any $n$ with $T(Y^n)$, (b) implies equality of rational and
numerical equivalence on $Y^n$ by Lemma~\ref{lem:jannsen}. Indeed,
Kimura finiteness and Frobenius semisimplicity both pass to tensor
powers. Such equality implies $V(Y^n)$ and hence $\Vnc(\Perf(Y^n))$ by
\eqref{eq:BMT}. Finally $V(Y^n)$ implies $V(Y^j)$ for $1\le j\le n$.
Pull a numerically trivial cycle back along the projection, using the
projection formula for numerical triviality. A zero-cycle of degree one
with rational coefficients on the remaining factors supplies a left
inverse by intersection and projection, also on all exterior powers.
This proves the last assertions.
\end{proof}

\begin{definition}\label{def:neat}
For a K3 surface $X/\F_q$, consider the orthogonal complement of the
geometric divisor classes in $H^2(X)(1)$. After replacing $\F_q$ by
$\F_{q^m}$, write the distinct Frobenius eigenvalues there in inverse
pairs $\alpha_i,\alpha_i^{-1}$, $1\le i\le d_m$. The surface is
\emph{neat} if for some $m$ the group generated by the $\alpha_i$ has
rank $d_m$. The empty set is allowed. This is
\cite[Definition 5.1 and Remark 5.2]{IIK2}.
\end{definition}

\begin{proof}[Proof of Theorem~\ref{thm:main} and \eqref{eq:witness}]
For every K3 surface over a finite field, Frobenius is semisimple and
the Tate conjecture holds for its square
\cite[Theorem 1.5]{IIK1}, \cite[Theorem 2.1 and Corollary 2.2]{IIK2}.
Apply Theorem~\ref{thm:finite}. For a neat surface, $T(X^n)$ holds for
all $n$ by \cite[Proposition 5.3]{IIK2}, using the reduction to the square
of Zarhin and Milne \cite{Zar96,Mil}. Ordinary K3 surfaces are neat
by Zarhin \cite{Zar93}. As $H^*(X)$ is even, \eqref{eq:Z} specializes
to \eqref{eq:introZ}.
\end{proof}

\section{A double plane over the field of three elements}\label{sec:example}

\subsection{The surface and its projector}
We now take $k=\F_3$ and use the surface of Elsenhans--Jahnel
\cite[Section 2.2.3, Example No.~12]{EJ}. In $\bP(1,1,1,3)$ it has equation
\[
\begin{gathered}
 w^2=l^2a_0^2+Q(b_0d_0-c_0a_0),\\
\begin{array}{ll}
 l=2x+2y, & Q=x^2+xy+2xz+y^2+z^2,\\
 a_0=x^2+2xy+2xz+2y^2+2z^2, & b_0=x^2+xy+2xz+2yz+z^2,\\
 c_0=2x^2+2xy+2xz+z^2, & d_0=2x^2+2xy+2y^2+yz .
\end{array}
\end{gathered}
\]
This is a smooth K3 surface. Write $o=(0:0:1:1)$, let $H$ be the pullback
of a line from the plane, and put $C=\{Q=0,\ w=la_0\}$ and $D=C-H$.
The curve $C$ maps isomorphically to a smooth conic. By adjunction and
the degree of the cover,
\[
                    H^2=2,\qquad H D=0,\qquad D^2=-4.
\]
The mutually orthogonal Tate projectors give
\begin{equation}\label{eq:p}
 \begin{aligned}
 p&=\Delta_X-o\times X-X\times o-\tfrac12 H\times H+\tfrac14 D\times D,\\
 M&=(X,p),\qquad
 h(X)=\one\oplus\LL^{\oplus 2}\oplus\LL^2\oplus M .
 \end{aligned}
\end{equation}
Here and below the intersection numbers and cycle classes of divisors
are denoted by the same letters when no confusion can result.

Let $F_X$ be the cubic Frobenius morphism, and use the normalized
pushforward $u=p\Gamma_{F_X}p/3$ on $M$. The polynomial for normalized
pullback on this summand is reciprocal, so the normalized pushforward
has the same characteristic polynomial $P$. Explicitly, in descending
order of degree, the coefficients of $3P$ are
\begin{equation}\label{eq:poly}
 (3,-1,3,-1,4,-2,5,-2,6,-2,6,-2,6,-2,5,-2,4,-1,3,-1,3).
\end{equation}
This follows from the computation in \cite{EJ}. For a check, the first
ten traces on the full $H^2$ of Frobenius pullback are
\[
          7,\ 1,\ 55,\ -107,\ 757,\ -1133,\ 3052,\ -16091,\ 4861,\ 41851.
\]
Divide the $j$th trace by $3^j$ and subtract two. Newton's identities
give the first half of $P$, including its nonzero middle coefficient.
Duality forces the remaining coefficients by reciprocity.

The polynomial is irreducible over $\Q$. Indeed, for $G=3P\bmod 5$,
successive fifth powers modulo $G$ give
\[
 T^{5^{20}}\equiv T\pmod G,\qquad
 \gcd(G,T^{5^4}-T)=\gcd(G,T^{5^{10}}-T)=1.
\]
These tests suffice since every proper divisor of $20$ divides $4$ or
$10$. No root is a root of unity, since the monic irreducible $P$ has
nonintegral coefficients. All geometric divisor classes are defined
over finite extensions, so $H,D$ span $\NS(X_{\bar k})_{\Q}$. Thus
$M$ is the transcendental Chow motive $t_2(X)$ in the sense of
\cite{KMP}. Finally $\#X(\F_3)=1+7+9=17\not\equiv1\bmod 3$, so $X$
is ordinary \cite[p.~1 of the preprint]{Tae}. In particular
Theorem~\ref{thm:main} applies.

Since the complementary summands in \eqref{eq:p} are Tate,
$\Knc(\Perf(X))$ is equivalent to Kimura finiteness of $M$ by
Proposition~\ref{prop:reflection}. This is equivalent to
$\bigwedge^{21}M=0$. In fact, under Kimura finiteness this exterior
power is Kimura-finite and its identity realizes as zero. Nilpotence
of that identity gives the vanishing. The converse follows from the
definition. The projector $p$ is a Chow correspondence, so no
semiorthogonal decomposition of $\Perf(X)$ enters this argument.

\subsection{The two dimensions}
Write $A=\End_{\Chow}(M)$ and
$I=\ker(A\to\End_{\num}(M))$. Put $E=\Q[T]/(P)$.

\begin{proposition}\label{prop:ranks}
There is an exact sequence of rational vector spaces
\[
                   0\longrightarrow I\longrightarrow A
                        \longrightarrow E\longrightarrow 0
\]
in which $u$ maps to $T\bmod P$. The ideal $I$ equals the kernel of
$\ell$-adic realization on $A$. If $\delta=\dim_{\Q}I$, then
\[
 \begin{array}{@{}lcc@{}}
 \toprule
 &\text{Chow dimension}&\text{Numerical dimension}\\
 \midrule
 \End(M)&20+\delta&20\\
 \CH^2(X\times X)_{\Q}&26+\delta&26\\
 \bottomrule
 \end{array}
\]
Moreover, any of the conditions in Theorem~\ref{thm:main} implies
$\delta=0$.
\end{proposition}

\begin{proof}
The graph of Frobenius commutes with every degree-zero correspondence
on $X$ defined over $k$. Indeed for $Z\in\CH^2(X^2)_{\Q}$ we have
$(F_X\times F_X)^*Z=9Z$. Push forward by $1\times F_X$ and divide by
nine to obtain
\[
             (F_X\times1)^*Z=(1\times F_X)_*Z .
\]
This is the asserted commutation, so $u$ is central in $A$.

On the $20$-dimensional realization of $M$ the centralizer of $u$ is
spanned over $\Ql$ by $1,u,\ldots,u^{19}$ because the spectrum is
simple. For $v\in A$ its coefficients in this basis are rational.
Indeed, testing against $u^i$ for $0\le i<20$ gives the rational
right-hand side $\tr(u^iv)$ and the invertible rational matrix
$(\tr(u^{i+j}))_{0\le i,j<20}$ of Lemma~\ref{lem:rational}.
The same test shows that a numerically trivial $v$ realizes as zero.
This identifies the numerical quotient with $E$ and proves the
assertion about $I$.

For a smooth projective geometrically connected variety over a finite
field the degree-zero part of its Chow group of zero-cycles is finite by
class field theory \cite{KS}. In particular $\CH_0(X)_{\Q}=\Q[o]$.
Together with the divisor calculation and $\Pic^0(X)=0$, this shows
that $p$ acts trivially on $\CH^*(X)_{\Q}$. Since $p$ is self-transpose,
all maps in either direction between $M$ and the Tate terms of
\eqref{eq:p} vanish. The latter terms contribute
$1^2+2^2+1^2=6$ dimensions, with nondegenerate trace pairing, to
$\End(h(X))=\CH^2(X^2)_{\Q}$. This proves both rows. The final
implication follows from Theorem~\ref{thm:main}(v) on the square.
\end{proof}

\begin{remark}\label{rem:generic}
At the generic point the same obstruction concerns the group
\[
                 A\simeq\CH_0(X_{k(X)})^0_{\Q}.
\]
Indeed the restriction from $\CH^2(X^2)_{\Q}$ to $\CH_0(X_{k(X)})_{\Q}$
is surjective by closure. Its kernel is spanned by $o\times X$ and
products of two divisors. To see this, apply localization first at the
generic points of curves in the source. A divisor on the constant
surface over such a field is a rational linear combination of $H,D$,
as the geometric Picard group is discrete with this rational basis
defined over $k$. Subtract the products so obtained. The remaining
supports over points contribute only multiples of $o\times X$.
These classes account for five of the six Tate dimensions, and
$X\times o$ accounts for the degree. This also follows from
\cite[Theorem 7.4.8]{KMP}. In particular the outstanding upper bound
asks whether the twenty projected Frobenius classes span this group.
\end{remark}

\subsection{A restriction on possible excess dimension}
The following separates two ways in which the upper bound could fail.
Here a summand with zero realization means a Chow summand whose entire
geometric $\ell$-adic cohomology is zero.

\begin{proposition}\label{prop:gap}
If $P(u)$ is composition-nilpotent and $\delta$ is finite then
$20\mid\delta$. This applies in particular under $\Vnc(\Perf(X^2))$.
If $0<\delta<20$, there is a nonzero central idempotent $e\in I$,
polynomial in $u$, such that $eA=I$ and $(1-e)A\simeq E$.
In that case $M$ has a nonzero direct summand with zero realization,
and $P(u)$ itself is a numerically trivial cycle on $X^2$ which is
not smash-nilpotent.
\end{proposition}
\begin{proof}
If $P(u)^m=0$, filter $I$ by $P(u)^jI$ for $0\le j\le m$.
Every successive quotient is an $E$-vector space, with $T$ acting by
left multiplication by $u$. This gives the divisibility. The class
$P(u)$ is numerically trivial by Proposition~\ref{prop:ranks}, so
\eqref{eq:BMT} and contraction give the assertion under
$\Vnc(\Perf(X^2))$.

Suppose $0<\delta<20$. Let $B$ be the characteristic polynomial of
multiplication by $u$ on $I$. Its degree is $\delta$, hence it is
coprime to $P$. Since $P(u)\in I$, Cayley--Hamilton on $I$ gives
$B(u)P(u)=0$. Choose $f\equiv0\bmod P$, $f\equiv1\bmod B$. Then
$e=f(u)$ is a central idempotent lying in $I$ and acting as the identity
on $I$. Consequently $eA=I\ne0$ and $(1-e)A\simeq A/I$. Moreover
$P(u)$ acts invertibly on $I$ by coprimality, so it cannot be
composition-nilpotent or smash-nilpotent.
\end{proof}

In particular the two entries in the middle column are simultaneously
$20$ and $26$ precisely when $I=0$. The proposition gives no upper bound
on $\delta$ and assumes no finite-dimensionality of $A$ in the table.

\subsection{What the square and cube detect}
For this example, let $B_n$ mean that rational and numerical
equivalence agree in every codimension on $X^n$, and put
$V_n=\Vnc(\Perf(X^n))$.

\begin{proposition}\label{prop:small}
Both $B_1$ and $V_1$ hold. Moreover,
\[
 \begin{aligned}
 B_2\ \Longleftrightarrow\ B_3
   &\ \Longleftrightarrow\ I=0,\\
 V_2\ \Longleftrightarrow\ V_3
   &\ \Longleftrightarrow\
        \text{every element of $I$ is smash-nilpotent on $X^2$}.
 \end{aligned}
\]
For each $n\ge4$ both $B_n$ and $V_n$ are equivalent to
$\Knc(\Perf(X))$.
\end{proposition}

\begin{proof}
The case $n=1$ follows from the description of the Chow groups of
$X$ in Proposition~\ref{prop:ranks}. For $n\ge4$ apply
Theorem~\ref{thm:main}, using the descent along projections in
Theorem~\ref{thm:finite}. The same descent gives $B_3\Rightarrow B_2$
and $V_3\Rightarrow V_2$. The assertions about $I$ are necessary by
restriction to the corner $A$ of $\CH^2(X^2)_{\Q}$ and \eqref{eq:BMT}.

For sufficiency, either condition on $I$ makes $P(u)$ nilpotent for
composition. We first check that no odd number of roots of $P$, allowing
repetitions, has product one. The $3$-adic Newton polygon of
\eqref{eq:poly} has vertices $(0,1),(1,0),(19,0),(20,1)$.
At a fixed place over $3$ in a splitting field there is exactly one
root of negative valuation and its inverse has positive valuation.
All other roots have valuation zero. By irreducibility, varying the
place puts any prescribed root in the negative position. In a product
equal to one, each root thus occurs as often as its inverse.

Over the splitting field of $P$, decompose $M$ by generalized
eigenvalues of $u$, using $P(u)^m=0$. Frobenius pullback on $M$ is
$3u^{-1}$ since pullback and pushforward compose to $9$. Consider a
summand of $h(X^n)$ with $j$ such eigenfactors and remaining Tate twist
$\LL^t$. On it Frobenius pullback is
\[
               3^{j+t}(\alpha_1\cdots\alpha_j)^{-1}
                        \quad\text{plus a nilpotent}.
\]
A cycle of codimension $r$ is an eigenvector of pullback with
eigenvalue $3^r$. If the scalar displayed above differs from $3^r$,
the difference of the operators is invertible on the summand. The
projected cycle must then vanish. As every complex absolute value of
each $\alpha_i$ is one, we require $r=j+t$ and
$\alpha_1\cdots\alpha_j=1$. Thus $j$ is even. These vanishings descend
to the original rational summands.

For $n\le3$ only $j=0$ and $j=2$ remain. Pure Tate terms have
nondegenerate numerical pairing. For $j=2$, the relevant group with the
Tate twist removed is
\[
        \Hom(\LL^2,M^{\tens 2})\simeq\End(M)=A
\]
by the self-transpose projector $p$ and duality. The numerical
kernel there is $I$. Projecting to direct summands preserves numerical
triviality, and reassembling the two-factor terms uses exterior products
with Tate generators and permutations. These operations preserve
smash-nilpotence, as do finite sums. This proves both sufficiency
statements.
\end{proof}

\section{Twenty explicit tests on the fourth power}\label{sec:relations}

For this surface no choice of an auxiliary correspondence is needed.
Use $M$ and $u$ from Section~\ref{sec:example}, set $x=u\tens 1$,
$y=1\tens u$ on $M^{\tens 2}$ and let $s$ be the symmetry. Here $1$ in
each tensor factor denotes the identity of $M$, namely $p$ on $X$.
We view $\End(M^{\tens 2})$ as the corner of
$\CH^4(X^4)_{\Q}$ cut out on both sides by $p\tens p$.

Let $\mathcal S$ be the space of symmetric polynomials $C(T,U)$ with
degree at most $19$ in each variable. It has dimension $210$. Put
\[
  R_C=(1-s)C(x,y),\qquad
  C_h(T,U)=\frac{P(T)h(U)-h(T)P(U)}{T-U}
           \quad (h\in\Q[T],\ \deg h<20).
\]
In particular $R_{C_1}$ is the divided difference
\eqref{eq:introZ} for the summand $M$. The polynomials $C_h$ belong to
$\mathcal S$. Denote by $\CH^4(X^4)_{\Q}/\!\sim_{\otimes\mathrm{nil}}$
the quotient by the subspace of smash-nilpotent cycles. Closure under
addition follows by expanding exterior powers.

\begin{theorem}\label{thm:twenty}
The map $C\mapsto R_C$ has numerical rank $190$ and numerical kernel
$\{C_h:\deg h<20\}$. For each nonzero rational polynomial $h$ of
degree less than $20$, the following are equivalent.
\begin{enumerate}
\item[\rm (a)] $\Knc(\Perf(X))$ holds.
\item[\rm (b)] $R_{C_h}=0$ in $\CH^4(X^4)_{\Q}$.
\item[\rm (c)] $R_{C_h}$ is smash-nilpotent.
\item[\rm (d)] $R_{C_h}$ is nilpotent under composition.
\end{enumerate}
Consequently the ranks in rational Chow groups and modulo
smash-nilpotence are both $190$ if \textup{(a)} holds, and both $210$
otherwise.
\end{theorem}
\begin{proof}
Over a splitting field, evaluation on the $20$ distinct roots of $P$
identifies $\mathcal S$ with the space of symmetric $20$-by-$20$
matrices by interpolation. On the alternating tensor of two distinct
eigenlines $R_C$ acts by $2C(\alpha,\beta)$, and it is zero on symmetric
tensors. Thus the realized rank of the family is $\binom{20}{2}=190$.
The trace pairing of $R_C$ with $R_{C'}$ is
\[
           4\sum_{\{\alpha,\beta\},\,\alpha\ne\beta}
                    C(\alpha,\beta)C'(\alpha,\beta).
\]
It is nondegenerate on the off-diagonal values, proving the numerical
rank assertion as well. The $C_h$ vanish off the diagonal and have
diagonal entries $P'(\alpha)h(\alpha)$. These give precisely the
$20$-dimensional kernel, also over $\Q$.

Under (a) all these numerical relations hold in Chow groups by
Theorem~\ref{thm:main}. Clearly (b) implies (c), and contraction gives
(d) from (c). Suppose now that $R_{C_h}^m=0$ under composition.
Multiply on the right by $(x-y)^m y^j$ for $0\le j<20$. After division
by $2^{m-1}$ we obtain
\[
     (1-s)\big(P(x)h(y)-h(x)P(y)\big)^m y^j=0.
\]
Taking the partial trace as in \eqref{eq:partial} gives
\begin{equation}\label{eq:htrace}
     P(u)^m\tr\big(h(u)^m u^j\big)=0\qquad(0\le j<20).
\end{equation}
The scalars here are $\sum_\alpha h(\alpha)^m\alpha^j$. They cannot
all vanish, by invertibility of the Vandermonde matrix and $h\ne0$
of degree less than $20$. Hence $P(u)^m=0$.

Split $M$ into generalized eigensummands as in
Theorem~\ref{thm:tensor}. On each equal-root square the operator
$C_h(x,y)$ is a unit, because its constant term is
$P'(\alpha)h(\alpha)$ and irreducibility of $P$ ensures that
$h(\alpha)\ne0$ for \emph{every} root. Therefore the alternating
square of every summand is zero by (d). This proves
$\bigwedge^{21}M=0$ and gives (a).

Finally a relation modulo smash-nilpotence is numerical, so its
polynomial must be some $C_h$. By what we just proved, any such
relation with $h\ne0$ forces (a), and then the entire numerical kernel
vanishes in Chow. The two rank alternatives follow.
\end{proof}

In particular the twenty classes
\[
       \kappa_j=\ch^{-1}(R_{C_{T^j}})\in K_0(X^4)_{\Q},
                     \qquad 0\le j<20,
\]
are all numerically trivial. If \textup{(i)} of Theorem~\ref{thm:main}
fails for this $X$, their images modulo tensor-nilpotence are linearly
independent. If it holds, all twenty classes vanish. The rank $190$
computed in cohomology alone cannot decide the alternative.

\subsection{A commutator formula for the numerical kernel}\label{subsec:commute}
One member of this family also tests the dimensions in
Proposition~\ref{prop:ranks}. Let $h_*$ be the unique polynomial of
degree less than $20$ with $P'h_*\equiv 1\bmod P$. Put
\begin{equation}\label{eq:defW}
             C=C_{h_*},\qquad
             W=\tfrac12(1-s)C(x,y).
\end{equation}
For a root $\alpha$ of $P$ let
$L_\alpha(T)=P(T)/((T-\alpha)P'(\alpha))$. These are the Lagrange
polynomials. Over a splitting field, interpolation gives the polynomial
identities
\begin{equation}\label{eq:interp}
 C(T,U)=\sum_\alpha L_\alpha(T)L_\alpha(U),\qquad
                   \sum_\alpha L_\alpha(T)=1 .
\end{equation}
The identities hold before imposing any relation on $u$.

\begin{proposition}\label{prop:commute}
Use $[b,c]=bc-cb$ and the notation of Proposition~\ref{prop:ranks}.
The following tests concern the same homologically trivial class $W$.
\begin{align}
 \Knc(\Perf(X)) &\quad\Longleftrightarrow\quad W=0,\label{eq:killW}\\
 \delta=0 &\quad\Longleftrightarrow\quad
        [W,v\tens 1]=0\quad\text{for every } v\in A,\label{eq:commW}\\
 P(u)=0 &\quad\Longleftrightarrow\quad W^2=W.\label{eq:idemW}
\end{align}
More precisely, the operator on $A$ defined by
\begin{equation}\label{eq:kernelproj}
             v\longmapsto -2\pts\big(s[W,v\tens 1]\big)
\end{equation}
is the projection onto $I$ along
$\operatorname{span}_{\Q}\{1,u,\ldots,u^{19}\}$.
\end{proposition}

\begin{proof}
The first equivalence is Theorem~\ref{thm:twenty}. For the second,
centrality of $u$ in $A$ and naturality of $s$ give
\[
    2s[W,v\tens 1]=(1\tens v-v\tens 1)C(x,y).
\]
Put $e_\alpha=L_\alpha(u)$ over the splitting field.
We have $\tr(e_\alpha)=1$ by realization, and
$\sum_\alpha e_\alpha=1$ by \eqref{eq:interp}. Hence
\begin{equation}\label{eq:normal}
       -2\pts\big(s[W,v\tens 1]\big)
          =v-\sum_\alpha \tr(v e_\alpha)e_\alpha .
\end{equation}
The sum on the right is Galois invariant and lies in the rational
span of the first twenty powers of $u$. It realizes as $v$ because
$v$ acts diagonally in the eigenbasis and $e_\alpha$ realizes as
the corresponding coordinate projector. The sum is zero on $I$ and
is the identity operation on the indicated span, by interpolation.
This proves the projection formula. In particular commutation for all
$v$ forces $I=0$.

Conversely, if $I=0$, then $P(u)=0$ and $A=\Q[u]$. Now
\[
              (x-y)C(x,y)=P(x)h_*(y)-h_*(x)P(y)=0 .
\]
Thus $(v\tens1-1\tens v)C(x,y)=0$ for all $v\in A$, proving
\eqref{eq:commW}. Also the $e_\alpha$ are then orthogonal idempotents.
By \eqref{eq:interp}, $C(x,y)$ is idempotent whenever $P(u)=0$.
It commutes with $(1-s)/2$, so $W^2=W$.

For the converse in \eqref{eq:idemW} we have an identity without
any hypothesis on $P(u)$.
\begin{equation}\label{eq:defect}
        2\pts\big((W-W^2)(x-y)P'(y)\big)=19P(u).
\end{equation}
Indeed $2(W-W^2)=(1-s)C(x,y)(1-C(x,y))$. The swap term has zero
partial trace by \eqref{eq:partial}. In the other term tracing the
second variable evaluates it at each root and sums. As
$C(T,\alpha)=L_\alpha(T)$ and
$(T-\alpha)P'(\alpha)L_\alpha(T)=P(T)$, the resulting polynomial is
$P(T)\sum_\alpha(1-L_\alpha(T))=19P(T)$.
This proves \eqref{eq:defect} and finishes the proof.
\end{proof}

\begin{remark}\label{rem:gram}
One can construct $W$ over $\Q$ directly from the $20$-by-$20$ trace
matrix $G=(\tr(u^{i+j}))_{0\le i,j<20}$ of Proposition~\ref{prop:ranks}.
In fact
\[
 W=\frac{1-s}{2}\sum_{0\le i,j<20}(G^{-1})_{ij}\,u^i\tens u^j.
\]
To see this, let $V=(\alpha^i)_{\alpha,i}$ be the evaluation matrix.
Then $G=V^{\mathsf t}V$ and $VG^{-1}V^{\mathsf t}=1$. Thus the
coefficient matrix $G^{-1}$ gives exactly the interpolating polynomial
in \eqref{eq:interp}. This gives a formula over $\Q$ without choosing roots.
\end{remark}

\begin{corollary}\label{cor:idempotent}
If $A$ is finite-dimensional, then $\Knc(\Perf(X))$ holds if and only
if $\bigwedge^2 M$ has no nonzero direct summand with zero realization.
If the two dimensions are exactly $20$ and $26$, the only additional
vanishing needed for $\Knc(\Perf(X))$ is that of the explicit
idempotent $W$.
\end{corollary}
\begin{proof}
Under Kimura finiteness a homologically trivial idempotent on
$\bigwedge^2 M$ is nilpotent and hence zero. Conversely, if $A$ is
finite-dimensional then $u$ is algebraic in $A$. Thus $x,y$ and $s$
generate a finite-dimensional algebra, since $x$ and $y$ commute,
$s^2=1$ and $sx=ys$. If Kimura finiteness fails, $W$ is algebraic
and non-nilpotent by Theorem~\ref{thm:twenty}. It is supported on the
alternating square. On that square its minimal polynomial has the
form $T^m B(T)$, with $m\ge1$, $B(0)\ne0$ and $\deg B>0$, since it
realizes as zero on a space of dimension $190$. The Chinese remainder
idempotent equal to zero modulo $T^m$ and one modulo $B$ gives a nonzero
summand with zero realization. If $\delta=0$, then $P(u)=0$ and
Proposition~\ref{prop:commute} makes $W$ itself idempotent.
\end{proof}

Thus the two dimension equalities ask for the vanishing of the
projection \eqref{eq:kernelproj} on $A$. Kimura finiteness asks for the
vanishing of $W$ as a Chow correspondence. Neither vanishing for this
surface is established here.

\section{The limit of the dimension argument}\label{sec:limit}

Can one reverse the last implication of Proposition~\ref{prop:ranks}
using only rigidity, the trace pairing and the Frobenius representation?
We give two abstract examples in categories of complexes with restricted
morphisms. In the first the dimensions are exactly $20$ and $26$ but the
fourth-power test fails. In the second the same realized data allow
infinite-dimensional endomorphisms. Neither example is claimed to
come from a Chow motive or a smooth proper dg category.

\begin{proposition}\label{prop:model}
There is a category as in Section~\ref{sec:criterion} with a self-dual
object $N$ and an isometry $a$ having characteristic polynomial $P$
of \eqref{eq:poly} on its purely even realization, such that
\[
 \End(N)=\End_{\num}(N)=E,\qquad
 \Hom(\one,N^{\tens j})\tens\Omega
       \twoheadrightarrow (H(N)^{\tens j})^{H(a)^{\tens j}=1}
        \quad (j\ge0).
\]
Nevertheless $N$ is not Kimura-finite.
\end{proposition}

\begin{proof}
Use finite-dimensional two-periodic complexes over $\Q$ with even
chain maps, before passing to homotopy. Cohomology with scalars extended
to $\Omega$ is symmetric monoidal by K\"unneth. Let $D$ be the
contractible complex $\Q\xrightarrow{1}\Q$ from even to odd degree,
with zero reverse differential. Put
\[
      J=\one\oplus D\oplus D^\vee,\qquad N=E\tens_\Q J .
\]
Give $J$ the orthogonal sum of the standard form on the unit and the
hyperbolic form on $D\oplus D^\vee$ given by evaluation and its
symmetric transpose. Give $E$ the symmetric form
$(z,w)\mapsto\Tr_{E/\Q}(z\bar w)$, where the involution takes
$t=T\bmod P$ to $t^{-1}$. Take the product form on $N$ and let $a$
be multiplication by $t$. Then $H(J)$ is one even line.

Start with the tensor powers of $N$ and generate morphisms by symmetries,
identities, multiplication by $E$, and the evaluation and coevaluation of the
form, using composition, rational linear combinations and tensor products.
Take the additive and idempotent completions, which preserve the original
morphism spaces. In a contraction from $N$ to $N$ the strands are paired
at each evaluation and coevaluation, so there is a single path joining the
free ends and possibly closed loops. Along a path the labels multiply,
with conjugation on reversal. Each loop gives a scalar. Thus $\End(N)=E$, and its trace form
is the nondegenerate field trace form since $J$ has Euler characteristic
one. Multiplication by $t$ preserves the form and commutes with the
labels, so all maps out of the unit realize in the indicated invariants.

The valuation argument in Proposition~\ref{prop:small} shows that every
invariant eigenbasis tensor has its factors paired by inverse roots.
Projecting the coevaluation to a chosen inverse pair gives a nonzero
tensor on that pair of lines. Such projections are available over
$\Omega$ by interpolation in $a$. Products and permutations give the
asserted surjectivity.

Finally, $P(a)=0$ already on the complex. After extending coefficients
each eigensummand of $N$ is a copy of $J$ as a complex. Its underlying
super vector space has dimensions $3\mid 2$, so its alternating square
is nonzero, even though its cohomology is one even line.
The operator \eqref{eq:introZ} restricts there to $2P'(\alpha)$ on the
alternating square for the root $\alpha$. It cannot be nilpotent.
Theorem~\ref{thm:tensor} finishes the proof.
\end{proof}

To recover both dimension counts, adjoin an independent integer grading
with degree-preserving maps and an even line $L$ of degree one. Take
$N$ in degree zero and put
$Y=\one\oplus L^{\oplus2}\oplus(L\tens N)\oplus L^2$.
Use Frobenius $3$ on $L$ and $a$ on $N$. There are no maps between
$\one$ and $N$, so $\dim_{\Q}\End(Y)=1+4+20+1=26$ with nondegenerate
trace pairing. On $\Hom(L^r,Y^{\tens n})$ for $n\le3$ numerical
equivalence is equality, since only zero or two $N$ factors contribute.
On the fourth power the nonzero alternating-square operator above gives
a numerically trivial class under duality. No tensor power vanishes,
as this would kill a composition power.

\begin{remark}\label{rem:inf}
The same realized data allow an indecomposable object with an
infinite-dimensional endomorphism algebra in the restricted category. Work in complexes over an algebraically
closed $\Omega$ containing a transcendental $c$ over $\Q$, and take
$N'=(E\tens\Omega)\oplus D_\Omega\oplus D_\Omega^\vee$ with the same
types of forms. Use the isometry $a'=(t,c,c^{-1})$, generating morphisms
over $\Q$ as above but with only integral powers of $a'$ as labels.
Closed loops are still rational, since
$\tr((a')^m)=\Tr_{E/\Q}(t^m)$ for all $m\in\Z$.
The path argument gives $\End(N')=\Q[a',(a')^{-1}]$, a Laurent
polynomial ring by transcendence of $c$. It has no nontrivial idempotent.
Its numerical quotient is $E$ by the trace formula. On cohomology the
contractible terms disappear, so the same interpolation proof supplies
all invariant tensors.
\end{remark}

\clearpage
\subsection*{AI disclosure}
OpenAI's Codex chose the research approach, conducted the investigation,
and generated this manuscript end to end. Codex developed the
mathematical arguments, wrote the proofs and exposition, performed the
computations, selected the references, and produced the \LaTeX{} source.
Codex's own checks do not constitute independent review.


\begin{thebibliography}{Tab3}

\bibitem[AK]{AK}
Y.~Andr\'e and B.~Kahn, with an appendix by P.~O'Sullivan,
\href{https://www.numdam.org/item/RSMUP_2002__108__107_0/}
{\emph{Nilpotence, radicaux et structures mono\"idales}},
Rend. Sem. Mat. Univ. Padova \textbf{108} (2002), 107--291.
\href{https://www.numdam.org/item/RSMUP_2005__113__125_0/}{Erratum},
ibid. \textbf{113} (2005), 125--128.

\bibitem[BMT]{BMT}
M.~Bernardara, M.~Marcolli and G.~Tabuada,
\doi{10.1515/crelle-2015-0068}{\emph{Some remarks concerning Voevodsky's
nilpotence conjecture}},
J. Reine Angew. Math. \textbf{738} (2018), 299--312.

\bibitem[Del]{Del}
P.~Deligne,
\href{https://www.numdam.org/item/PMIHES_1974__43__273_0/}
{\emph{La conjecture de Weil. I}},
Publ. Math. IH\'ES \textbf{43} (1974), 273--307.

\bibitem[DPM]{DPM}
A.~Del Padrone and C.~Mazza,
\doi{10.1016/j.crma.2005.07.010}{\emph{Schur finiteness and nilpotency}},
C. R. Math. Acad. Sci. Paris \textbf{341} (2005), 283--286.
\arxiv{1010.3922}.

\bibitem[EJ]{EJ}
A.-S.~Elsenhans and J.~Jahnel,
\href{https://math.nyu.edu/~tschinke/books/finite-fields/final/bothmer/fq_count.pdf}
{\emph{K3 surfaces of Picard rank one which are twofold covers of the
projective plane}}, Section 2.2.3, p.~8.

\bibitem[IIK1]{IIK1}
K.~Ito, T.~Ito and T.~Koshikawa,
\emph{CM liftings of K3 surfaces over finite fields and their applications
to the Tate conjecture},
Forum Math. Sigma \textbf{9} (2021), e29. \arxiv{1809.09604}.

\bibitem[IIK2]{IIK2}
K.~Ito, T.~Ito and T.~Koshikawa,
\doi{10.1090/jag/840}{\emph{The Hodge standard conjecture for self-products
of K3 surfaces}},
J. Algebraic Geom. \textbf{34} (2025), 299--330. \arxiv{2206.10086}.

\bibitem[Jan]{Jan}
U.~Jannsen,
\href{https://epub.uni-regensburg.de/556/1/05-2006.pdf}
{\emph{On finite-dimensional motives and Murre's conjecture}},
in \emph{Algebraic Cycles and Motives}, vol.~2, London Math. Soc.
Lecture Note Ser. \textbf{344}, Cambridge University Press, 2007,
112--142. Numbering refers to the linked preprint.

\bibitem[KMP]{KMP}
B.~Kahn, J.~P. Murre and C.~Pedrini,
\doi{10.1017/CBO9781107325968.009}{\emph{On the transcendental part of the
motive of a surface}},
in \emph{Algebraic Cycles and Motives}, vol.~2, London Math. Soc.
Lecture Note Ser. \textbf{344}, Cambridge University Press, 2007,
143--202.

\bibitem[KS]{KS}
K.~Kato and S.~Saito,
\emph{Global class field theory of arithmetic schemes},
in \emph{Applications of Algebraic $K$-Theory to Algebraic Geometry and
Number Theory}, Contemp. Math. \textbf{55}, Amer. Math. Soc., 1986,
255--331.

\bibitem[Kim]{Kim}
S.-I.~Kimura,
\emph{Chow groups are finite dimensional, in some sense},
Math. Ann. \textbf{331} (2005), 173--201.

\bibitem[Mil]{Mil}
J.~S. Milne,
\emph{On the Tate and standard conjectures over finite fields},
\arxiv{1907.04143}.

\bibitem[Tab1]{Tab}
G.~Tabuada,
\doi{10.4171/JNCG/134}{\emph{Chow motives versus noncommutative motives}},
J. Noncommut. Geom. \textbf{7} (2013), 767--786.

\bibitem[Tab2]{TabTP}
G.~Tabuada,
\doi{10.1090/proc/14768}{\emph{A note on Grothendieck's standard
conjectures of type $C^+$ and $D$ in positive characteristic}},
Proc. Amer. Math. Soc. \textbf{147} (2019), 5039--5054.
Section numbers refer to \arxiv{1710.04644}.

\bibitem[Tab3]{Survey}
G.~Tabuada,
\href{https://math.mit.edu/~tabuada/SurveyConjectures2_Tabuada.pdf}
{\emph{Noncommutative counterparts of celebrated conjectures}},
Section~2.10.

\bibitem[Tae]{Tae}
L.~Taelman,
\doi{10.1515/crelle-2018-0023}{\emph{Ordinary K3 surfaces over a finite field}},
J. Reine Angew. Math. \textbf{761} (2020), 141--161. \arxiv{1711.09225}.

\bibitem[Voe]{Voe}
V.~Voevodsky,
\doi{10.1155/S1073792895000158}{\emph{A nilpotence theorem for cycles
algebraically equivalent to zero}},
Int. Math. Res. Not. \textbf{1995}, no.~4, 187--199.

\bibitem[Yin]{Yin}
Q.~Yin,
\href{https://ems.press/journals/cmh/articles/13123}
{\emph{Finite-dimensionality and cycles on powers of K3 surfaces}},
Comment. Math. Helv. \textbf{90} (2015), 503--511. \arxiv{1404.0171}.

\bibitem[Zar1]{Zar93}
Yu.~G. Zarhin,
\emph{Transcendental cycles on ordinary K3 surfaces over finite fields},
Duke Math. J. \textbf{72} (1993), 65--83.

\bibitem[Zar2]{Zar96}
Yu.~G. Zarhin,
\emph{The Tate conjecture for powers of ordinary K3 surfaces over finite
fields}, J. Algebraic Geom. \textbf{5} (1996), 151--172.

\end{thebibliography}
\end{document}